\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\definecolor{tilec}{HTML}{CFE0E8}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={From free to wired critical random-cluster loops in Jordan domains},
  pdfauthor={Yan Ru Pei},
  pdfkeywords={random-cluster model, wired boundary conditions, planar duality, conformal loop ensemble, scaling limit}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CLE}{\mathrm{CLE}}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{\bfseries From free to wired critical random-cluster loops\\ in Jordan domains}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25765816}{\nolinkurl{https://doi.org/10.5281/zenodo.25765816}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle

\begin{abstract}
We deduce the scaling limit of critical random-cluster loops with wired boundary conditions from the free boundary limit in bounded Jordan domains. For \(1\le q<4\) on the square lattice, after removal of one exterior loop, the full unmarked collection converges to nested \(\CLE_\kappa\), where \(\kappa=4\pi/\arccos(-\sqrt q/2)\). We give two drawings of the wire, one of which retains the random states of the perimeter edges. The difficulty with planar duality is that the free dual graph can have cut vertices even when the primal boundary is simple. Among the dual cycles enclosing a fixed interior box we choose one of maximal enclosed area. Each part left outside meets the cycle at just one vertex, and uniform convergence of the primal boundary to a Jordan curve forces all these parts to have vanishing diameter. This gives a matching of loops for every configuration. We take the free boundary theorem as given. Its proof uses a whole-plane result of OpenAI whose proof is disputed.
\end{abstract}

\section{The wired limit}

In a lattice square the centres of the cells form a smaller lattice square. Thus one can pass directly from free to wired boundary conditions by duality, as observed in \cite[Section~1.1]{Pei}. A single cell protruding from a side gives the dual graph a leaf. A wider region joined through one cell can leave a whole family of dual cycles attached at a single vertex. We show how to use the free boundary theorem in the presence of arbitrarily many such attachments.

\paragraph{Domains and distance.}
We compare closed curves as unrooted, unoriented curves, using
\[
 d(\ell,\ell')=\inf_{\theta}\sup_{t\in S^1}|\ell(t)-\ell'(\theta(t))|,
\]
where \(\theta\) ranges over homeomorphisms of the circle. We identify curves at distance zero. In particular one can insert pauses in a traversal. A continuous nondecreasing change of time of degree one is a uniform limit of homeomorphisms, as one sees by interpolating its lift with the identity.

Let \(D\) be a bounded Jordan domain. For each \(n\) let \(\lambda_n\) be a simple nearest-neighbour cycle of \(\delta_n\Z^2\), let \(Q_n\) be the closed Jordan disk it bounds, and take for \(G_n\) all lattice edges in \(Q_n\), including those of \(\lambda_n\), with their endpoints. We assume
\begin{equation}\label{eq:domain}
 \delta_n\longrightarrow0,\qquad d(\lambda_n,\partial D)\longrightarrow0 .
\end{equation}

We count loops with multiplicity. A matching of cost at most \(\varepsilon\) is a partial bijection with \(d\le\varepsilon\) on matched pairs and diameter at most \(\varepsilon\) for each unmatched loop on either side \cite[Section~1.1]{Pei}. This specifies the uniform matching topology. Equivalently, for the matching metric one can charge half the diameter for each unmatched loop and take the infimum of the maximum charge or paired distance. This changes the infimum by at most a factor of two and gives the triangle inequality by composition, since
\(\lvert\diam\ell-\diam\ell'\rvert\le 2d(\ell,\ell')\).
We consider nonconstant loops and require only finitely many above each positive diameter.

\paragraph{Law and drawing.}
Fix \(1\le q<4\). We use the critical parameter of Beffara and Duminil-Copin \cite{BDC} and write
\[
 p=\frac{\sqrt q}{1+\sqrt q},\qquad x=\frac{p}{1-p}=\sqrt q,
 \qquad \kappa=\frac{4\pi}{\arccos(-\sqrt q/2)}.
\]
The random-cluster (FK) law gives an open edge set \(\omega\) weight proportional to \(x^{|\omega|}q^{k(\omega)}\). We count all connected components, including isolated vertices. For the wired law we identify all vertices of the perimeter \(\lambda_n\) when counting components. The free law makes no identifications.

For the first drawing, take every perimeter edge open, whatever its sampled state. As in \cite[Section~1.1]{Pei}, place a closed axis-parallel square of side \(\delta_n/2\) at each vertex and at the midpoint of each open edge, with the specified point as centre. Take the outer and all inner boundaries of each cluster of tiles. These are the medial loops in the tile drawing. Delete just the outer boundary of the cluster containing the perimeter and call the remaining collection \(\Gamma_n^{\mathrm w}\).

\begin{theorem}\label{th:main}
Assume the free boundary limit of \cite[Theorem~1]{Pei}. For every fixed \(1\le q<4\) and every sequence satisfying \eqref{eq:domain}, under the critical wired FK law on \(G_n\),
\[
  \Gamma_n^{\mathrm w}\ \xrightarrow{\ \mathrm{law}\ }\ \text{nested }\CLE_\kappa\text{ in }D
\]
in the uniform matching metric. The same holds with the outside wire of Section~\ref{sec:wire}, which retains the sampled perimeter states, after deletion of its exterior loop. Both conclusions concern unmarked loops at all nesting levels.
\end{theorem}

\paragraph{The input.}
Theorem~1 of \cite{Pei} uses exactly \eqref{eq:domain} and the same tiles. Under the free law it gives joint convergence of the outer boundaries of clusters meeting the perimeter and of all remaining loops. The limit separates the loops of a nested conformal loop ensemble \(\CLE_\kappa\) according to whether they meet \(\partial D\). We use only their multiset union. This operation is continuous since the two matchings combine at the larger of their costs.

The proof in \cite{Pei} uses the whole-plane convergence asserted in the preprint of OpenAI \cite[Theorem~1.1(ii)]{OAI}. Jardine's public audit \cite[Finding~1]{Jardine} disputes that proof. It argues that the derivation of the power saving in \cite[Eq.~(9.7)]{OAI} for mixed second differences would also apply to the undifferenced observable, contradicting other estimates there. The reply in \cite[Section~1.1]{Pei} and \cite[Theorem~1 and Section~6]{Saving} points out where the bound uses the reduction to a bounded number of marked steps after differencing. That argument for one estimate assumes other statements of \cite{OAI}. The whole-plane proof remains disputed. Our finite-volume identities and geometric comparison are independent of this input.

\paragraph{Earlier work and the comparison.}
Liu, Wu and Zhuang explicitly anticipate the wired conclusion by duality just after \cite[Conjecture~3.1]{LWZ}. Their collection distance asks for a nearby partner for each sufficiently large loop in both directions. Our matching requires distinct partners and keeps multiplicities.

For \(q=2\), Kemppainen and Smirnov \cite[Theorem~1.1]{KS} prove convergence of the FK Ising loops together with their exploration tree. On their admissible wired domains they take boundary edges open and use the common loops of the wired model and its free dual \cite[Definition~1.2 and Sections~1.2.1--1.2.2]{KS}. They compare collections by Hausdorff distance in a space of loops after conformal mapping \cite[Section~1.4, Eq.~(8)]{KS}. Here we match individual loops in the original plane for every approximation satisfying \eqref{eq:domain}. In a wired square, OpenAI \cite[Proposition~15.7]{OAI} identifies matched loops when either partner stays away from the wall.

For wired connection events, \cite[Sections~4 and~6]{Potts} uses the free model on dual domains and then bounds probabilities in general domains by monotonicity between two approximations. A comparison of individual loops needs control of how their arcs join. We first identify the wired loops exactly with free loops on the graph of cell centres. Inside that graph we find a simple cycle which still converges to \(\partial D\) in traversal order. The free law restricts exactly to the disk of the cycle. Adding back the rest changes each affected loop by replacing short arcs, with a uniform bound on the matching cost independent of the number of replacements.

\section{The free graph inside the wire}

Suppress \(n\). Let \(H\) have one vertex at the centre of each elementary cell in \(Q\), with edges between the centres of cells sharing a side. A polygonal path through the interior of \(Q\) between any two centres can be chosen to avoid grid vertices and to cross sides transversely. Hence \(H\) is connected. Its edges cross precisely the nonperimeter edges of \(G\), including any such edges with both endpoints on \(\lambda\).

\begin{lemma}\label{le:dual}
Declare an edge of \(H\) open when the primal edge it crosses is closed. Under the wired law these dual edges have the free FK law on \(H\). With the perimeter drawn open, \(\Gamma^{\mathrm w}\) is exactly the collection of all tile loops of this dual configuration.
\end{lemma}

\begin{proof}
In the wired law the perimeter states are independent Bernoulli variables of parameter \(p\), independent of all other states. Off the perimeter the law is the free law on \(G\) conditioned to have the entire perimeter open. Indeed opening \(\lambda\) in the free model gives precisely the wired component count, with the perimeter cluster counted once.

Apply ordinary planar duality, including the exterior face \cite[Eqs.~(4.6b)--(4.7)]{Sokal}. For a set \(A\) of open edges and the complementary set \(A^*\) in the plane dual, the components of \(A^*\) are the faces of \((V(G),A)\). Euler's formula gives
\[
 k(A^*)=|A|-|V(G)|+1+k(A).
\]
Thus \(x^{|A|}q^{k(A)}\) is proportional to \((q/x)^{|A^*|}q^{k(A^*)}\), and \(q/x=x\). Opening \(\lambda\) closes every dual edge incident to the exterior vertex. Deleting this isolated vertex leaves the free law on \(H\). Equivalently, one can remove the separate leaves in the wired dual of \cite[Section~5.3, \emph{Dual quads}]{Pei}.

Let \(R\) and \(T\) be the primal and dual occupied tile unions, respectively. Write \(Q_a=\{z:\dist_\infty(z,Q)\le a\}\). The four corners, four side midpoints and centre of each primal cell give a three-by-three array of tiles covering its closed \(\delta/4\) enlargement. Each midpoint belongs to precisely one colour. Thus
\[
 R\cup T=Q_{\delta/4},\qquad
 \operatorname{int}R\cap\operatorname{int}T=\varnothing,\qquad
 T\subset\operatorname{int}Q .
\]
Indeed, every dual edge tile lies across the common side of two cells and stays clear of its endpoints.

For \(0<a<\delta/2\), the boundary of \(Q_a\) is a single simple polygon, by the offset construction of \cite[Section~5.2]{Pei}. Move the sides out by \(a\), extending them at convex corners and shortening them at reflex corners until adjacent lines meet. The interior cells at each boundary vertex form one block of one, two or three cells. These give exactly the convex, straight and reflex cases. Nonincident grid edges are at least \(\delta\) apart in the sup norm, so unrelated offsets cannot meet. This accounts for the entire boundary since each exterior point at distance \(a\) has a nearest boundary side or vertex.

At each interior tile corner the opposite vertex and cell-centre tiles have different colours, ruling out a checkerboard \cite[Section~2.2]{Pei}. The interfaces are therefore disjoint simple polygons. Nor can two clusters of the same colour meet only at a corner, since two incident edge tiles both meet the tile of their common endpoint. The perimeter cluster has outer boundary \(\partial Q_{\delta/4}\), and each remaining boundary is an interface with \(T\), counted once on either side. This proves the identity.
\end{proof}

\section{A dual cycle of maximal area}

The graph \(H\) contains the entire dual lattice graph on and inside each of its simple cycles. Indeed, \(H\) lies in the open Jordan interior of \(Q\), so the closed disk of such a cycle lies there too. Its dual sites are centres of cells in \(Q\), and all dual edges in the disk are present.

Fix two closed axis-parallel boxes of positive area in \(D\), one strictly inside the other. For large \(n\) the larger box lies in the interior of \(Q_n\). Indeed, by \eqref{eq:domain} the straight-line homotopy between close parametrizations of \(\lambda_n\) and \(\partial D\) misses the box and preserves winding about each of its points. A rectangle of \(H_n\) inside the larger box can then enclose the smaller one.

Choose a simple cycle \(C_n\) of \(H_n\) of greatest enclosed area among those enclosing the smaller box. Write \(B_n\) for the full dual lattice graph on and inside \(C_n\). In particular
\(\diam C_n\ge c>0\) uniformly in \(n\).

\begin{lemma}\label{le:cycle}
Every component of \(H_n\) with the vertices of \(B_n\) deleted attaches to just one vertex of \(C_n\). For \(v\in C_n\) let \(A_v\) consist of \(v\), all components attached there and all edges joining them to \(v\). The edges of \(B_n\) and the \(A_v\) partition those of \(H_n\). Moreover,
\[
 d(C_n,\partial D)\longrightarrow0,\qquad
 r_n:=\max_{v\in C_n}\diam A_v\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
\emph{Single attachments.}
There is no simple path of \(H\) joining two distinct vertices of \(C\) and lying otherwise outside the closed disk of \(C\). Such a path would split the exterior on the sphere into two parts. The part containing infinity has boundary consisting of the path and one of the two arcs of \(C\). This simple cycle encloses the old disk and the other part, of positive area. This contradicts maximality. The argument includes a path of a single edge. Hence there are no additional edges between vertices of \(B\), and connectivity and planarity give the claimed decomposition.

\emph{Following the perimeter.}
To recover the order of traversal of \(C\), walk along \(\lambda\) and record a closed walk \(W\) in \(H\). At the midpoint of each perimeter edge record the centre of the unique interior cell along it. Between consecutive midpoints follow the centres of the interior cells at the intervening vertex in their sector order. There are one, two or three consecutive cells, so this gives a pause, one step or two steps. Both the perimeter arc and this piece of \(W\) stay within \(\delta\) of that vertex. Thus we may parametrize \(W_n\) so that \(W_n\to\gamma\) uniformly, where \(\gamma\) is a fixed injective parametrization of \(\partial D\).

An edge \(h\) of \(H\) crossing a primal edge \(e\) occurs in \(W\) once for each endpoint of \(e\) on \(\lambda\). Exactly at those endpoints the sector traversal crosses between the cells on either side of \(e\). The two elementary dual squares incident to \(h\) are centred at the two endpoints of \(e\). Each square is present in \(H\) precisely when its centre is interior to \(Q\), since this requires all four cells there.

An edge of \(B\) off \(C\) has both incident squares in \(B\), so \(W\) misses it. An edge of \(C\) has its inward square in \(B\). Its outward square cannot be present in \(H\). Otherwise, follow the other three sides of that square, cutting at visits to \(C\). At least one piece lies off \(C\), since the square is on the exterior side. Such a piece would be a forbidden exterior path. Consequently \(W\) traverses each edge of \(C\) exactly once.

Between successive steps along edges of \(C\), the walk can only leave and return at the same vertex, by the single attachment property. Erasing these excursions leaves a closed walk using every edge of a simple cycle once. This is \(C\) in cyclic order. In particular, for each \(v\in C\) there is one intervening time interval \(I_v\) at \(v\), possibly reduced to a point, containing all excursions there.

\emph{Uniform control.}
The endpoints of \(I_v\) have the same \(W_n\)-image. By uniform convergence and uniform continuity of \(\gamma^{-1}\), their circle distance tends to zero uniformly in \(v\). Hence the shorter arc between them has \(W_n\)-image of diameter tending uniformly to zero. The complementary arc to \(I_v\) contains the traversal of all edges of \(C_n\), of diameter at least \(c\). It follows that
\[
 \max_v\diam W_n(I_v)\longrightarrow0.
\]
Replacing each such interval by a pause at \(v\) gives \(C_n\) with pauses, proving \(d(C_n,\partial D)\to0\).

Finally, a vertex of \(A_v\) other than \(v\) attaining a coordinate maximum or minimum lacks the corresponding neighbour in \(H\), since all its neighbours belong to \(A_v\). Its cell therefore has a perimeter side and \(W\) visits its centre, necessarily in \(I_v\). The root \(v\) itself is also visited there. Thus the coordinate bounding rectangle of \(W(I_v)\) contains \(A_v\), edges included. This gives
\[
 r_n\le\sqrt{2}\max_v\diam W_n(I_v)\longrightarrow0 .\qedhere
\]
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.63cm,y=0.63cm,line width=0.55pt,font=\small]
 \fill[tilec] (-4,-3) rectangle (0,0);
 \draw[black!45,step=1] (-4,-3) grid (0,0);
 \draw[dualc,line width=0.9pt,step=1] (0,0) grid (2,2);
 \draw[black,line width=0.9pt] (-4.5,-3.5)--(.5,-3.5)--(.5,-.5)--(2.5,-.5)
    --(2.5,2.5)--(-.5,2.5)--(-.5,.5)--(-4.5,.5)--cycle;
 \draw[ink,line width=1.6pt] (-4,-3) rectangle (0,0);
 \fill (0,0) circle (2.3pt);
 \node[above left,inner sep=2pt] at (0,0) {\(v\)};
 \draw[ink,->] (-5.2,-1.5) node[left] {\(C\)} --(-4.08,-1.5);
 \node[above] at (1,2.5) {\(\lambda\)};
 \draw[dualc,->] (3.2,1.5) node[right] {\(A_v\)} --(2.06,1.5);
 \begin{scope}[shift={(6.5,-2.6)},scale=1.48]
  \fill[tilec] (0,0) rectangle (1,1);
  \fill[dualc!15] (0,1) rectangle (1,3) (1,0) rectangle (3,1);
  \draw[black!45] (0,2)--(1,2) (2,0)--(2,1);
  \draw[ink,line width=1.4pt] (0,1)--(0,0)--(1,0);
  \draw[ink,dashed,line width=1.1pt] (0,1)--(1,1)--(1,0);
  \draw[dualc,line width=1.6pt] (0,1)--(0,3)--(1,3)--(1,1)--(3,1)--(3,0)--(1,0);
  \node at (.5,.5) {\(v\)};
  \fill (0,1) circle (1.6pt) (1,0) circle (1.6pt);
  \node[left] at (0,1) {\(a\)};
  \node[below] at (1,0) {\(b\)};
  \draw[->] (1.85,1.85) node[above right,inner sep=1pt] {elbow} --(1.06,1.06);
 \end{scope}
\end{tikzpicture}
\caption{Left, two arrays of cells share one corner cell. Their centre graphs meet only at \(v\). Right, suppose \(v\) is isolated in the open configuration on \(B\) and only its two outward edges open in \(A_v\). On the loop through the root tile the dashed arc from \(a\) to \(b\) is replaced by the longer solid path. The two paths share the elbow.}
\label{fig:root}
\end{figure}

\section{Matching the loops}

For any configuration on \(H\), write \(k_H,k_B,k_{A_v}\) for the component counts of its restrictions, including isolated vertices. The cut-vertex factorization \cite[Eq.~(4.2)]{Sokal} here reads
\[
 k_H=k_B+\sum_{v\in C}(k_{A_v}-1).
\]
Indeed, gluing \(A_v\) at \(v\) merges just one pair of components. Since the edge sets partition \(E(H)\), the free FK law on \(H\) therefore restricts exactly to the free law on \(B\).

\begin{lemma}\label{le:match}
For every configuration on \(H_n\) there is a matching of cost at most \(r_n+\delta_n\) between its tile loops and those of its restriction to \(B_n\).
\end{lemma}

\begin{proof}
Let \(K\) be the occupied tile union of \(B\). For each \(v\), let \(S_v\) consist of the occupied tiles of \(A_v\) except for the vertex tile at \(v\), already in \(K\). The centres of these tiles lie in \(A_v\), so \(\diam S_v\le r_n+\delta_n\) whenever \(S_v\) is nonempty.

Distinct vertex tiles are disjoint. An edge tile meets only the vertex tiles at its endpoints, along whole sides. Two distinct edge tiles can meet only at a corner, for perpendicular edges at a common vertex. Thus the \(S_v\) are pairwise disjoint and \(S_v\cap K\) consists exactly of the sides of the \(v\)-tile corresponding to open edges from \(v\) into \(A_v\). A corner shared with an edge tile of \(B\) is already on one of these sides.

When present, the contact is a single proper arc \(J_v\) of \(\partial K\). Indeed, at a convex corner of \(C\) the only available directions are the two consecutive outward ones. At a straight vertex the inward edge belongs to \(B\), leaving one direction. At a reflex corner all four edges belong to \(B\). This uses the underlying graph, regardless of which edges in \(B\) are open. The contact arcs are disjoint, and every old loop retains at least one edge outside them.

Consider the boundary edges after adding the tiles. The tile-corner rule in Lemma~\ref{le:dual} gives disjoint simple polygons both before and after the addition, treating absent edges as closed. All old edges outside the contact arcs persist. The edges of \(J_v\) disappear since tiles now occupy both sides. At the elbow of a two-sided arc three quadrants are occupied, and both boundary edges there are new (Figure~\ref{fig:root}). At each endpoint of \(J_v\) there is one unchanged edge and hence one new edge. All new edges lie on added tiles. By disjointness of the \(S_v\), the new edges in \(S_v\) have degree two except at the two endpoints, where they have degree one. They therefore give a path joining those endpoints and possibly some cycles. With no contact there can only be cycles.

Replace each \(J_v\) by its path. This gives a distinct new loop for each old loop, in the same cyclic order on the unchanged pieces. Match those pieces identically and traverse each arc and its replacement over the same time interval. Both lie in \(S_v\), and every unmatched loop also lies in a single \(S_v\). Hence the maximum of the diameters suffices even if one loop visits many attachments.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} for the open perimeter]
Translate \(B_n\) by \((-\delta_n/2,-\delta_n/2)\) onto \(\delta_n\Z^2\). By Lemma~\ref{le:cycle} this is the full graph of a simple lattice cycle satisfying \eqref{eq:domain}. Its configuration has free law by the factorization above. The free boundary theorem therefore gives the stated limit for its unmarked loops. Translation moves each loop by at most \(\delta_n\). Lemmas~\ref{le:dual} and~\ref{le:match} couple the untranslated loops to \(\Gamma_n^{\mathrm w}\) with deterministic error at most \(r_n+\delta_n\to0\). This proves the convergence.
\end{proof}

\section{An outside wire with random perimeter edges}\label{sec:wire}

Identifying vertices in the law still leaves a choice of planar drawing. For instance, if all sampled edges are closed and we draw only the vertex tiles, each perimeter vertex has its own loop. There is then no distinguished exterior loop enclosing the perimeter. We specify a wire that keeps the sampled perimeter states.

Use \(Q_a,R,T\) from the proof of Lemma~\ref{le:dual}. Start with the drawing with open perimeter and add a solid primal collar between \(\partial Q_{\delta/4}\) and \(\partial Q_{\delta/3}\). At each sampled-closed perimeter edge \(e\), cut through its midpoint tile with a dual rectangle \(F_e\). In tangential and normal coordinates about the midpoint of \(e\), set
\[
 F_e=[-\delta/8,\delta/8]\times[-\delta/4,\delta/4].
\]
Precisely, the dual and primal regions are
\[
 T'=T\cup\bigcup_{e\ \mathrm{closed\ on}\ \lambda}F_e,
 \qquad R'=\overline{Q_{\delta/3}\setminus T'} .
\]
Draw the boundaries of the components of \(R'\) and delete \(\partial Q_{\delta/3}\).

\begin{proof}[Proof of Theorem~\ref{th:main} for the outside wire]
Each cut leaves two strips attached to the endpoint tiles. The collar is connected by the offset construction and meets every perimeter vertex tile. At a reflex corner it can meet the vertex tile only at a corner, but the cuts stay clear of that corner. The vertex tile, the two incident perimeter strips or tiles and the collar fill all four quadrants there. Inside \(Q_{\delta/4}\) the primal region is contained in \(R\), with every nonperimeter open tile unchanged. The collar touches only the perimeter cluster, so the resulting vertex connectivity is precisely the wired one.

The rectangles are pairwise disjoint. For perpendicular edges the midpoint coordinates differ by at least \(\delta/2\) in each direction and the corresponding half-widths sum to \(3\delta/8\). For parallel edges some coordinate differs by at least \(\delta\). Each \(F_e\) meets \(T\) only along a central subinterval of a side of the interior cell tile. Indeed, perpendicular edge tiles stop at least \(\delta/4\) from the normal centreline of the cut, and there is no interior cell across \(e\). This remains true when several perimeter edges face the same exterior cell, as in a bay one cell wide. Their cuts stay separate, as do the dual leaves in \cite[Section~5.3]{Pei}.

Thus each cut replaces one interval of a dual loop by the other three sides of a rectangle of diameter less than \(\delta\). The intervals are disjoint, so this gives a bijection between the loops of \(\partial T\) and \(\partial T'\) at cost at most \(\delta\). The latter are exactly the loops left after removal of the single exterior loop of \(R'\). The first part of the theorem now applies.
\end{proof}

\section*{AI assistance}
AI tools were used to develop the proof, search the literature, carry out separate informal checks of the argument and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}